\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Semi-continuous spectral invariants, III: Lagrangian detection and spectral localization},
  pdfauthor={Yuan Gao},
  pdfsubject={Symplectic geometry},
  pdfkeywords={Floer cohomology, spectral invariants, Novikov field}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\T}{\mathbb T}
\newcommand{\cR}{\Lambda_{\ge0}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\rSH}{\overline{\mathrm{SH}}}
\DeclareMathOperator{\SH}{SH}
\DeclareMathOperator{\SC}{SC}
\DeclareMathOperator{\CF}{CF}
\DeclareMathOperator{\HF}{HF}
\DeclareMathOperator{\QH}{QH}
\DeclareMathOperator{\CO}{CO}
\DeclareMathOperator{\Tel}{Tel}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\osc}{osc}

\DeclareMathOperator{\Int}{Int}
\numberwithin{equation}{section}
\title[Lagrangian detection and spectral localization]{Semi-continuous spectral invariants, III:\newline Lagrangian detection and spectral localization}
\author{Yuan Gao}
\address{School of Mathematics, Nanjing University, Nanjing, Jiangsu Province 210093, China}
\email{yuangao@nju.edu.cn} \urladdr{}
\date{December 15, 2026}

\begin{document}
\begin{abstract}
Let $K_P$ be the union of parallel Lagrangian fibers of a symplectic torus over a compact zero-dimensional parameter set $P$.
We identify the closed subalgebra generated by the units of clopen pieces of $K_P$ with $C(P,\Lambda)$, where the Novikov field $\Lambda$ carries its valuation topology.
The identification is isometric, and the relative closed--open maps recover point evaluations.
For a continuous Hamiltonian profile constant along each fiber, continuation changes the spectral valuation to the infimum of the coefficient valuation plus the time integral of the profile.
We construct integral cocycles on sequences and Cantor families whose reduced classes lie outside the ambient image.
A family of fibers detects the subalgebra exactly when its parameters are dense in $P$.
On the subgroup of Hamiltonian maps generated by paths preserving each fiber, the two-sided selector is the oscillation of the fiberwise action characters.
We compute its kernel and the completion of the metric quotient, and show why an idempotent supported on several fibers has unbounded inverse defect.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}

On a two-torus, a sequence of disjoint essential annuli accumulating on a circle supports classes that extend to no neighborhood \cite[Theorem~3.2]{PartII}.
Their restrictions distinguish arbitrarily late annuli.
Here we replace the annuli by Lagrangian fibers and ask which classes their closed--open maps detect, and how the spectral values of those classes depend on the Hamiltonian.

Two comparisons are needed.
The relative closed--open map takes values in relative Lagrangian Floer cohomology.
To read off a scalar, we identify this target isometrically with the ordinary cohomology of a fiber.
To pass from finite decompositions to a compact family of fibers, we need a norm estimate independent of the number of pieces.
We obtain that estimate by working over the Novikov valuation ring before passing to the field.

Throughout the geometric statements let
\begin{equation}\label{eq:model}
 M=\T_p^n\times\T_q^n,\qquad
 \omega=\sum_{j=1}^n A_j\,dp_j\wedge dq_j,\quad A_j>0,
 \qquad K_P=P\times\T_q^n,
\end{equation}
where $P$ is a nonempty compact zero-dimensional subset of a proper coordinate cube of $\T_p^n$.
Zero-dimensional means that $P$ has a clopen basis.
For $C\subset P$ put $K_C=C\times\T_q^n$, and write $L_p=\{p\}\times\T_q^n$.
Use rational ground coefficients, the universal Novikov field $\Lambda$, its valuation $\nu$, and its valuation ring $R=\cR$.
The grading is integral and $\Lambda$ has degree zero.
We use only Hamiltonian orbits contractible in the ambient torus.
On the open side we use the component of paths with endpoints on $L_p$ containing the constant paths.

The notation $\rSH_M^*(K;\Lambda)$ means reduced supported cohomology, the quotient of cycles by the closure of boundaries. Its spectral valuation is
\[
 \sigma_K([z])=\sup_b v(z+db).
\]
Full cohomology is denoted $\SH_M^*(K;\Lambda)$, without a bar.
Our signs are $\omega(X_H,\cdot)=dH$ and $c_M(a;0)=\nu_A(a)$, where $\nu_A$ is the minimum coefficient valuation in a rational cohomology basis.
We use \emph{integral coefficients} to mean coefficients in $R$.

\begin{theorem}[The coefficient sector and its detection]\label{thm:main-sector}
For \eqref{eq:model} there is a canonical unital isometric algebra embedding
\begin{equation}\label{eq:main-embedding}
 \iota_P:C(P,\Lambda)\longrightarrow\rSH_M^0(K_P;\Lambda),
 \qquad \sigma_{K_P}(\iota_P(f))=\inf_{p\in P}\nu(f(p)).
\end{equation}
We give $\Lambda$ its valuation topology and $C(P,\Lambda)$ the uniform norm, with valuation $v_P(f)=\inf_{p\in P}\nu(f(p))$.
For a clopen $C\subset P$, the image of its indicator $1_C$ is the component unit $e_C$, characterized by restriction to $1_{K_C}$ and zero on $K_{P\setminus C}$.
The image $E_P$ of \eqref{eq:main-embedding} is exactly the closure of the finite clopen-unit span.

For each $p\in P$, the relative closed--open map of Tonkonog--Varolgunes is
\[
 \CO_{P,p}:\SH_M^*(K_P;\Lambda)\longrightarrow\HF^*(L_p,K_P;\Lambda).
\]
In the stated path sector there is a unit-preserving isometry
\[
 J_{P,p}:\HF^*(L_p,K_P;\Lambda)\longrightarrow H^*(L_p;\Lambda),
\]
with the ordinary coefficient valuation on the right. In this relative target full and reduced cohomology coincide. Consequently its degree-zero unit coefficient defines a map
\[
 \lambda_p:\rSH_M^0(K_P;\Lambda)\longrightarrow\Lambda,
 \qquad \nu(\lambda_p(x))\ge\sigma_{K_P}(x),
 \qquad \lambda_p(\iota_P(f))=f(p).
\]
Every element of $E_P$ can be realized in one fixed completed telescope by a convergent sum of cocycles representing successive differences of finite linear combinations of clopen units.
In particular, for clopen $C_m\subset P$ and $a_m\ge m$, $m\ge2$, the series $\sum_mT^{a_m}1_{C_m}$ has an explicit integral cocycle realization.
No canonical full lift or equality of full and reduced closed-string cohomology is asserted.
\end{theorem}

Define $F_{P,h}$ to equal $h(t,p)$ on $S^1\times L_p$, and $+\infty$ off $S^1\times K_P$, for a continuous real function $h$ on $S^1\times P$.
Bounded continuation, with the scalar-shift marking fixed in Section~\ref{sec:weighted}, gives an isomorphism $I_h$ from the reduced unweighted theory to that of $F_{P,h}$.
Put $\iota_{P,h}=I_h\iota_P$.

\begin{theorem}[Marked spectral formula]\label{thm:main-weighted}
For every $f\in C(P,\Lambda)$ and continuous $h:S^1\times P\to\R$,
\begin{equation}\label{eq:main-weighted}
 \sigma_{F_{P,h}}(\iota_{P,h}(f))
 =\inf_{p\in P}\left(\nu(f(p))+\int_0^1h(t,p)\,dt\right).
\end{equation}
If $H$ is a smooth Hamiltonian satisfying $H_t|_{L_p}=h(t,p)$ for every $p\in P$, its flow preserves each labeled fiber, and \eqref{eq:main-weighted} computes its intrinsic supported spectral value on this marked sector.
No restriction is imposed on its smooth behavior off $K_P$.
\end{theorem}

We prove Theorem~\ref{thm:main-sector} in Sections~\ref{sec:finite}--\ref{sec:completion} and Theorem~\ref{thm:main-weighted} in Section~\ref{sec:weighted}.
For example, take $P=\{0\}\cup\{2^{-m}:m\ge2\}$.
An integral cocycle has evaluations $f(0)=0$ and $f(2^{-m})=T^m$.
Its reduced valuation is $2$, and the profiles $p$ and $-p$ change it to $9/4$ and $7/4$, respectively.
Section~\ref{sec:examples} gives this computation and examples on Cantor sets and their products.

Evaluations on a subset $S\subset P$ detect $E_P$ exactly when $S$ is dense.
Hence no finite family of fibers detects $E_P$ when $P$ is infinite.
Under the integral grading the ambient degree-zero image consists of scalar units, so nonconstant functions give nonambient classes.
Here detection means that the joint kernel on $E_P$ is zero.

For a nonempty clopen $C$ the selector of $e_C$ is minus the minimum of the integrated Hamiltonian over $C$.
Its value on a path plus its value on the inverse is the oscillation over $C$, which grows linearly for smooth profiles separating two fibers.
Thus the idempotent relation alone gives no bound for the inverse defect.
Taking $C=P$ gives a pseudonorm on the subgroup generated by paths preserving each labeled fiber.
Section~\ref{sec:group} proves its descent, image and exact kernel, and identifies the completion of the quotient with $C(P,\R)/\R$.

\subsection{Relation to earlier work}

We use Varolgunes's restriction maps and finite descent \cite{VarolgunesMV}, the reduced cohomology of Groman \cite{Groman}, and the coherent closed-string operations of Abouzaid, Groman and Varolgunes \cite{AGV}.
Tonkonog and Varolgunes constructed the relative open theory and unital closed--open maps \cite{TV}.
For the distinction between unit survival and spectral information after reduction, see \cite{MSV}.
Part~I fixes the strict integral models, the continuation identifications and the ambient comparison \cite[Theorem~3.3, Section~3.4 and Theorem~5.7]{PartI}.
The smooth-domain calculation used for the annuli in Part~II \cite[Lemma~3.1]{PartII} does not apply directly to a Cantor family.

Ordinary Lagrangian spectral invariants satisfy Lagrangian control and continuity \cite{LZ,Kawasaki}.
The calculation in Section~\ref{sec:open} relates these ordinary targets to the completed relative theory in our setting.
Single-fiber action homomorphisms are known \cite{Zapolsky}.
We identify their oscillation with the two-sided intrinsic selector and compare its behavior with the duality hypotheses in spectral quasimorphism constructions \cite{EP,Lanzat,FOOO}.

The functions here record coefficients of units on clopen pieces.
In family Floer theory, the parameter space also includes local systems and the constructions give analytic mirror spaces and coherent sheaves \cite{Abouzaid,Yuan}.
The ambient selectors in \cite{BuhovskyTanny} and the deformation and symplectic-form comparisons in \cite{GromanDeformation,SunPerturbation} address different questions.
For the neighborhood-continuity question raised in \cite[version~1, Section~1.7.4]{DG}, see \cite[Theorems~2.8 and~3.2, Remark~3.4]{PartII}.

\subsection*{Acknowledgments and AI Declaration}
The author thanks Yuhan Sun for discussions on most of the questions considered in this paper and for explaining many of the technical aspects of spectral invariants.

ChatGPT drafted most of the text of this manuscript. The text was subsequently checked and revised under the author's direction.

\section{Strict filtered models}\label{sec:setup}

The universal Novikov field over $\Q$ consists of sums $\sum_j a_jT^{r_j}$ with real exponents locally finite below every bound and tending to $+\infty$.
The minimum occurring exponent is $\nu$, with $\nu(0)=+\infty$.
Its norm is $e^{-\nu}$.
Both $\Lambda$ and $R=\{\nu\ge0\}$ are complete.
A map is contractive if it does not decrease valuation.

For a bounded-below lower semicontinuous extended function $F$, choose smooth nondegenerate Hamiltonians $H_i<H_{i+1}<F$ increasing to $F$.
In the energy-weighted basis the finite Floer complex is free over $R$, with coefficient valuation.
The differential and monotone continuation count solutions with weight
\[
 T^{E_{\rm top}},\qquad
 E_{\rm top}=\omega(B)+\int H_+(t,\gamma_+(t))\,dt-\int H_-(t,\gamma_-(t))\,dt\ge0.
\]
Monotone higher homotopies have the same integral estimate. With $s$ the continuation shift, the telescope has differential
\begin{equation}\label{eq:telescope}
 d(a,b)=(da+(s-\id)b,-db),\qquad
 \SC_<(F;R)=\widehat{\Tel}(\CF(H_i;R)).
\end{equation}
Completion is degreewise and consists of coordinate families tending to zero in norm.
Field extension of this lattice is exactly the corresponding $c_0$ space over $\Lambda$: each such family has one common lower valuation bound, so a single scalar moves it into the integral lattice.
In particular the field complex is Banach.
Write $\chi_K=0$ on $S^1\times K$ and $\chi_K=+\infty$ elsewhere, and put $\SC_M(K;R)=\SC_<(\chi_K;R)$.
For $F=\chi_K$, all acceleration Hamiltonians are strictly negative on $K$.

We use the integral comparisons of Part I \cite[Theorem~3.3]{PartI}, based on \cite[Section~3.2]{VarolgunesMV} and \cite[Theorems~1.4 and~1.9]{AGV}.
The algebraic comparison cones are degreewise free before completion.
We apply \cite[Proposition~5.30]{AGV} to these cones and then extend the integral maps and homotopies to the completions.
For $K\subset L$, ordered comparison induces the contractive restriction $\SC_M(L;R)\to\SC_M(K;R)$.
For products with the field unit we use the unital construction of \cite[Proposition~2.5, Sections~5.4--5.5]{TV} and its compatibility with ambient PSS and restrictions \cite[Theorems~2.19--2.20]{MSV}.
The valuation estimate for this product follows by cancellation of the scalar shifts on the two inputs and the output \cite[Section~5.4, after Proposition~5.9]{PartI}.
It therefore descends continuously to reduced cohomology \cite[Proposition~4.4]{PartI}.

For a field complex $C$, write $Z=\ker d$ and $B=\im d$.
We use the quotient-norm and scalar/comparison rules of \cite[Propositions 4.2--4.3]{PartI}.
The value $\sup_b v(z+db)$ is minus the logarithm of the quotient seminorm, and is unchanged when $B$ is replaced by $\overline B$.
Hence infinite valuation means reduced vanishing and may not mean full vanishing.
The reduced space $Z/\overline B$ is Banach.
Indeed, for a rapidly Cauchy subsequence in the quotient, lift successive differences with norms within a factor of two of their quotient norms and sum the lifts in the closed Banach space $Z$.
This proves completeness without spherical completeness of $\Lambda$.

For the whole torus, strict acceleration to zero gives the positive ideal $\Lambda_{>0}$ in degree zero over $R$ \cite[Section 3.3.3]{VarolgunesMV}; see also \cite[Section 3.4 and Example 3.7]{PartI}.
The field unit has representatives of valuation arbitrarily close to zero from below.
If it survives reduction, then
\begin{equation}\label{eq:unit-norm}
 \sigma_K(1_K)=0.
\end{equation}
This is the surviving-unit normalization of \cite[Corollary 5.10]{PartI}.
The lower bound follows from negative constant minorants and the comparison for the ambient unit \cite[Theorem 5.7]{PartI}; the product inequality and $1_K^2=1_K$ give $s\ge2s$ for its finite value $s$, proving the upper bound.

\section{Finite disjoint decomposition and component units}\label{sec:finite}

\begin{lemma}[Integral lifting and the quotient norm]\label{lem:integral-norm}
Let $r_i:C_R\to D_{i,R}$, $1\le i\le N$, be contractive chain maps of complete standard lattice complexes.
Suppose the direct sum of their induced maps is an isomorphism on integral cohomology.
On scalar extension to $\Lambda$, the restriction map is an isomorphism on full cohomology and
\begin{equation}\label{eq:finite-norm}
 \sigma_C(x)=\min_i\sigma_{D_i}(r_ix).
\end{equation}
It also induces an isometric isomorphism on reduced cohomology.
\end{lemma}
\begin{proof}
Localization $R\to\Lambda$ is flat, giving the full isomorphism.
Contractivity gives $\sigma_C(x)\le\min_i\sigma_{D_i}(r_ix)$.
For the other direction, choose any real $a$ strictly below the right side, allowing that side to be infinite.
Represent each $r_ix$ by a cycle $z_i$ with $v(z_i)>a$.
Then $T^{-a}z_i$ lies in $D_{i,R}$.
Lift the tuple of its integral cohomology classes to $H(C_R)$ and choose an integral cycle $z$ representing the lift.
Over the field $T^az$ and $x$ have the same restriction tuple, so injectivity identifies their full classes.
Thus $\sigma_C(x)\ge a$.
Taking the supremum proves \eqref{eq:finite-norm}; no endpoint attainment or filtered chain inverse was used.

The equality identifies the subspaces of classes of infinite valuation on both sides.
Quotienting by them proves reduced injectivity and isometry.
For surjectivity lift any finite tuple of reduced classes to full classes and use full surjectivity.
\end{proof}

\begin{proposition}[Finite disjoint descent]\label{prop:disjoint}
For pairwise disjoint compact supports $K_1,\ldots,K_N$, the restriction map
\[
 \SH_M^*\left(\coprod_iK_i;R\right)\longrightarrow\bigoplus_i\SH_M^*(K_i;R)
\]
is an isomorphism. On full field cohomology it satisfies \eqref{eq:finite-norm}, and on reduced field cohomology it is an isometric isomorphism.
\end{proposition}
\begin{proof}
Choose disjoint neighborhoods and smooth nonnegative defining functions vanishing exactly on the respective compact sets and equal to one outside their neighborhoods.
Such functions are obtained by positive sums of smooth bumps on the complements, followed by cutoffs.
Their derivatives have disjoint supports, so the functions Poisson commute.
Integral finite Mayer--Vietoris \cite[Theorem 1.3.4]{VarolgunesMV}, in the formulation of \cite[Definition 2.17 and Theorem 2.18]{MSV}, applies inductively with its restriction arrows.
Intersections are empty.
The empty supported integral complex is contractible: for the ray $H+j$ the continuation shift raises valuation by one, and $-\sum_{m\ge0}s^m$ inverts $s-\id$ in \eqref{eq:telescope}.
The Mayer--Vietoris sequence therefore reduces to the displayed isomorphism.
Lemma~\ref{lem:integral-norm} proves the norm assertions.
\end{proof}

\begin{proposition}[Clopen units]\label{prop:clopen}
Let $\pi:K\to P$ be a continuous surjection from a compact support onto a compact zero-dimensional Hausdorff space.
Suppose the reduced supported unit of every fiber $K_p=\pi^{-1}(p)$ is nonzero.
For a finite clopen partition $P=\coprod_iP_i$ into nonempty sets, there are unique full field classes $e_{P_i}$ with component restriction equal to the unit on $\pi^{-1}(P_i)$ and zero on the other pieces.
They satisfy
\begin{gather}\label{eq:idempotents}
 e_{P_i}^2=e_{P_i},\qquad e_{P_i}e_{P_j}=0\ (i\ne j),\qquad \sum_i e_{P_i}=1_K,\\
 \sigma_K\left(\sum_i\lambda_i e_{P_i}\right)=\min_i\nu(\lambda_i).
 \label{eq:unit-span}
\end{gather}
Under refinement, each unit is the sum of the units of the pieces into which it splits.
We put $e_\varnothing=0$ and use the same notation for a unit and its reduction.
For every $\epsilon>0$, $T^\epsilon e_{P_i}$ has an integral full lift; no integral lift of $e_{P_i}$ itself is asserted.
\end{proposition}
\begin{proof}
The pieces are disjoint compact sets, so Proposition~\ref{prop:disjoint} defines the classes uniquely.
Their units survive reduction by further restriction to any fiber.
Equation~\eqref{eq:unit-norm} normalizes these units.
Restrictions respect products and the field unit, so the component tuples prove \eqref{eq:idempotents}, and \eqref{eq:finite-norm} proves \eqref{eq:unit-span}.
On a common refinement the two definitions have the same tuple and hence agree.
Finally $T^\epsilon1_M$ has an integral lift in the strict ambient object \cite[Section 3.4, integral-endpoint discussion]{PartI}.
Restrict it to one component, take zero on the others, and lift the tuple through integral descent.
Its field image is $T^\epsilon e_{P_i}$.
\end{proof}

We now verify the geometric hypothesis without applying a smooth-domain theorem at a singular limit.

\begin{lemma}[Survival on fiber unions]\label{lem:fiber-unit}
For every nonempty compact $P\subset\T_p^n$, the reduced unit on $K_P$ is nonzero and has valuation zero.
\end{lemma}
\begin{proof}
Choose autonomous nonnegative smooth functions $G_j(p)$ which vanish on a neighborhood of $P$ and increase pointwise to $+\infty$ off $P$.
For example use $j\psi(j\phi(p))$, where $\phi\ge0$ is smooth with zero set $P$, and $\psi$ is nondecreasing, zero on $[0,1]$ and one on $[2,\infty)$.
Viewed on $M$, these form a numerical cofinal acceleration for $\chi_{K_P}$ \cite[Lemmas 5.1 and 5.6]{PartI}.
Every orbit has constant $p$ and linear $q$ motion.
A nonconstant periodic orbit winds nontrivially in at least one $q$ coordinate and is not ambient-contractible.
Hence $G_j$ is slow relative to $M$, independently of its slope.
The ordinary slow-selector formula \cite[Proposition 4.1]{UsherEnergy} gives $c_M(1;G_j)=\min G_j=0$ in our convention.
The scalar-extension and sign conventions are verified in \cite[Lemma 8.1 and equation (9.4)]{PartI}.
Applied only to the ambient unit, \cite[Theorem 5.7]{PartI} gives $\sigma_{K_P}(1_{K_P})=\sup_jc_M(1;G_j)=0$, proving nonzero reduction.
Strict accelerations can equally be obtained by small perturbations of $G_j-\epsilon_j$; stability gives the same limit.
\end{proof}

This proves the clopen-unit assertions directly in every dimension.
No supported K\"unneth theorem enters.
In dimension two the proper fiber union has a complement containing an essential annulus, so it is not one of the crossing-grid examples with finite complement bound in Part I \cite[Theorem 7.3 and Proposition 11.4]{PartI}.

\section{Relative Lagrangian cohomology and fiber evaluations}\label{sec:open}

The tangent trivializations give orientations and spin structures on $M$ and $L_p$; use the induced relative spin data.
The long exact sequence of the pair, together with $\pi_2(M)=0$ and the injective coordinate inclusion $\pi_1(L_p)\to\pi_1(M)$, gives
\begin{equation}\label{eq:relative-homotopy}
 \pi_2(M,L_p)=0.
\end{equation}
Thus the fibers are weakly exact, have no nonconstant holomorphic disks, and admit the tautologically unobstructed construction in \cite[Section 2.3]{TV}.
Spheres do not bubble either.
Use the trivial relative-path component throughout.
Gluing a cap to a contractible closed input of a closed--open disk shows that its output lies in this component.

Following \cite[Section~6.1]{TV}, we denote by $\HF^*(L_p,K_P;R)$ the cohomology of the completed telescope of $\CF^*(L_p,H_i;R)$ for a strict acceleration on $K_P$.
Its field version agrees with cohomology of the scalar-extended complex by flatness.

\begin{proposition}[An explicit open comparison]\label{prop:open-model}
In the geometry \eqref{eq:model}, the ordinary continuation marking gives a unit-preserving isometric isomorphism
\begin{equation}\label{eq:open-iso}
 J_{P,p}:\HF^*(L_p,K_P;\Lambda)\xrightarrow{\ \sim\ }H^*(L_p;\Lambda).
\end{equation}
The relative open field complex has closed boundaries. The comparison is compatible with restriction between fiber unions containing $L_p$.
\end{proposition}
\begin{proof}
Choose a strictly increasing smooth base acceleration $g_i(p)$, equal to $-\epsilon_i$ on an open neighborhood $U_i$ of $P$, tending to zero on $P$ and to infinity off it, where $\epsilon_i\downarrow0$.
Such a ray is obtained from the flat functions in Lemma~\ref{lem:fiber-unit} with strict negative shifts.
Fix
\[
 f(q)=\sum_{j=1}^n\cos(2\pi q_j).
\]
It has exactly $2^n$ nondegenerate critical points.
Fix the standard flat base metric and proper neighborhoods $U_i$, and put $d_i=\min_{p\in\T_p^n}(g_{i+1}(p)-g_i(p))>0$.
Choose $\delta_i>0$ so that
\[
 \delta_i\|f\|_\infty<\tfrac14\min\{\epsilon_i,d_{i-1},d_i\}
 \quad(i\ge2),
\]
using $\min\{\epsilon_1,d_1\}$ for $i=1$, and require
\[
 \delta_i\left\|(A_j^{-1}\partial_{q_j}f)_j\right\|_\infty
 <\tfrac12\operatorname{dist}(P,\T_p^n\setminus U_i).
\]
Also require this displacement bound to be less than half the base injectivity radius.
These are finitely many positive upper bounds at each index and can be met simultaneously.
Since $\epsilon_i\to0$, also $\delta_i\to0$.
The Hamiltonians $G_i=g_i+\delta_i f$ are negative on $K_P$, where $G_i\le-\epsilon_i+\delta_i\|f\|_\infty<0$, and globally
\[
 G_{i+1}-G_i\ge d_i-(\delta_i+\delta_{i+1})\|f\|_\infty>d_i/2>0.
\]
Each trajectory starting on $L_p$ stays in $U_i\times\T_q^n$ for time one, because its base velocity has the indicated bound.
There $g_i$ is constant, so $q$ is constant and the base displacement is $\delta_i(A_j^{-1}\partial_{q_j}f(q))_j$.
The injectivity-radius bound prevents wrapping in the base, so the endpoint belongs to $L_p$ exactly when $df(q)=0$.
At a critical point the derivative of the displacement map is the invertible Hessian of $f$ multiplied by the positive diagonal matrix $\delta_i\operatorname{diag}(A_j^{-1})$.
Thus there are exactly $2^n$ constant, nondegenerate chords, all in the trivial path component.
Ordinary Hamiltonian orbit nondegeneracy is not needed for this open acceleration; its chords are nondegenerate.

The chord indexed by $q$ has action
\[
 a_i(q)=-\epsilon_i+\delta_i f(q)<0,\qquad
 |a_i(q)|\le b_i:=\epsilon_i+\delta_i\|f\|_\infty\longrightarrow0.
\]
Equation~\eqref{eq:relative-homotopy} makes the symplectic area of a relative strip between these constant chords zero.
Every differential or continuation coefficient is therefore a rational signed count times $T^{a_{\mathrm{out}}-a_{\mathrm{in}}}$.
In the action-rescaled basis $E_{i,q}=T^{a_i(q)}q$, all these matrices are over $\Q$: multiplying the input by $T^{a_{\mathrm{in}}}$ leaves precisely $T^{a_{\mathrm{out}}}$ at the output.
Ordinary weakly exact self-Floer cohomology over $\Lambda$ is $H^*(L_p;\Lambda)$, of total dimension $2^n$ \cite[Proposition 2.6(2)]{TV}.
The chain rank is already $2^n$, so every stage differential is zero.

The ordinary marking is itself defined over $\Q$ in the $E$ bases.
Indeed, compare with the ordinary Morse complex of $L_p$ by the weakly exact PSS comparison, taking the Morse generators with zero action.
Capping a comparison configuration at its constant Floer chord gives a relative class of zero symplectic area by \eqref{eq:relative-homotopy}; the Morse portions add no area.
The same energy identity therefore gives a rational signed count times $T^{a_i(q)}$ for a Morse-to-Floer coefficient, which becomes rational in the basis $E_{i,q}$.
Thus the ordinary PSS isomorphism and its inverse on cohomology are ground-field maps in these bases.
Ordinary continuation commutes with this comparison, so the continuation matrices are invertible over $\Q$ with the ordinary marking.
An invertible ground-field matrix and its inverse are both contractive for the coefficient valuation, since every nonzero rational coefficient has valuation zero.

Put $V=H^*(L_p;\Q)$ and let $J_i$ be the ordinary marked identification of the $i$th field complex with $V\otimes\Lambda$.
For a raw generator, $J_i(q)$ is $T^{-a_i(q)}$ times a ground-field vector.
Hence
\begin{equation}\label{eq:open-estimates}
 \nu_V(J_i x)\ge v(x),\qquad
 v(J_i^{-1}u)\ge\nu_V(u)-b_i,
 \qquad J_{i+1}\kappa_i=J_i.
\end{equation}
All comparison errors are uniformly bounded and tend to zero at late stages.
Consequently $J_i$ on each coordinate is a bounded isomorphism of the completed open telescope to the telescope of the constant identity ray $V\otimes\Lambda$, with zero internal differential.
Its cohomology is $V\otimes\Lambda$: summation of the unshifted coordinates gives the quotient map, and a zero-sum family $a$ has the $c_0$ primitive (in the constant ray)
\[
 \beta_i=\sum_{k>i}a_k,
 \qquad (s-\id)\beta=a.
\]
The shift-minus-identity is injective on $c_0$. These formulas also prove closedness of its range and hence of the original boundary range.

In the original coordinates the cohomology map is $Q(a,b)=\sum_iJ_i a_i$, which is contractive by \eqref{eq:open-estimates}.
Conversely, $u\in V\otimes\Lambda$ is represented by $J_N^{-1}u$ in any arbitrarily late unshifted summand.
Its valuation is at least $\nu_V(u)-b_N$.
Letting $N\to\infty$ proves exact isometry.
This does not assert an integral inverse or an attained strict endpoint.

The marking was ordinary continuation at each stage, so continuation to a ray for a smaller fiber union containing $L_p$ induces the identity on $V$.
The same conclusion follows by interleaving rays and the ordinary continuation composition law.
Units agree with ordinary PSS by the unit construction in \cite[Sections 5--6]{TV}; therefore \eqref{eq:open-iso} is unit-preserving.
These observations prove its stated canonicity and naturality.
\end{proof}

\begin{proposition}[Closed--open norm and coefficient]\label{prop:CO}
The closed--open map to \eqref{eq:open-iso} is contractive on spectral valuations and induces the maps $\lambda_p$ in Theorem~\ref{thm:main-sector}. For every clopen $C\subset P$,
\begin{equation}\label{eq:CO-clopen}
 \lambda_p(e_C)=1_C(p).
\end{equation}
\end{proposition}
\begin{proof}
Fix $\epsilon>0$ and add $\epsilon$ to the closed and open acceleration Hamiltonians, as in the raised construction of \cite[Section~6.2]{TV}.
Its strong order requires an autonomous intermediary between the input and output Hamiltonians.
This condition holds for our unweighted supports: after discarding finitely many terms of each ray so that both are positive, the raised open ray $O_j=G_j+\epsilon$ is autonomous and positive.
For a positive raised closed input $H_i$ (including the shift), the continuous function $\max_t H_i(t,x)$ is strictly below $\epsilon$ on $K_P$.
Compactness and cofinality give a late $O_j$ with $O_j(x)>\max_t H_i(t,x)$ everywhere; $O_j$ itself is the required intermediary.
The same choice can dominate any finite collection of inputs.
For restriction to a smaller fiber union, the larger-support inputs remain strictly below $\epsilon$ on the smaller support, so advancing output stages provides the strong order for each continuation square.
The gluing and contractibility statements of \cite[Remark 5.2, Lemmas 5.3--5.4, and Section 6.2]{TV} therefore supply the coherent disk-with-continuation families within the admissible spaces.
The resulting map $\CO_\epsilon$ between raised telescopes and its restriction homotopies are $R$-linear: their disks have one interior input and one boundary output, equal weights, a boundary-vanishing perturbation one-form, and nonnegative topological energy throughout the parameter families.
In this weakly exact model disks and spheres cannot bubble, so the compactifications have only the usual broken configurations.
The maps and homotopies consequently extend continuously to the completed complexes.

The passage back to the strict unraised theories must retain its marking.
By \cite[Lemma 5.9 and Remark 5.10]{TV} and their open versions in Section 6.1, the scalar comparison $c_{0,\epsilon}$ is $T^\epsilon$ times the raw energy-basis identity.
Thus it shifts the spectral valuation by exactly $\epsilon$ on each side.
The defining square
\[
 c^{\rm op}_{0,\epsilon}\CO
 =\CO_\epsilon c^{\rm cl}_{0,\epsilon}
\]
and contractivity of $\CO_\epsilon$ give
\[
 \sigma^{\rm op}_0(\CO x)+\epsilon
 \ge\sigma^{\rm cl}_0(x)+\epsilon.
\]
The shifts cancel, giving zero loss for $\CO$.
The map preserves units by \cite[Lemma~6.1]{TV}.
Since the open target has closed boundaries, a closed-string class of infinite valuation maps to zero there.
Therefore $\CO$ factors through reduced closed cohomology.

The degree-zero target in \eqref{eq:open-iso} is $\Lambda1_{L_p}$, isometrically.
Its coefficient is $\lambda_p$ and satisfies the asserted inequality on the entire reduced degree-zero domain.
For \eqref{eq:CO-clopen}, restrict the closed class further to $L_p$.
Its value is $1_{L_p}$ if $p\in C$, and zero otherwise, by finite descent.
The corresponding open restriction is the identity under Proposition~\ref{prop:open-model}.
Closed--open naturality and preservation of the unit now give exactly \eqref{eq:CO-clopen}.
\end{proof}

\section{Completion and detection by fibers}\label{sec:completion}

\begin{theorem}[Coefficient functions on a zero-dimensional base]\label{thm:general-sector}
Under the hypotheses of Proposition~\ref{prop:clopen}, the clopen-unit map extends uniquely to a canonical unital isometric algebra embedding
\[
 \iota_\pi:C(P,\Lambda)\hookrightarrow\rSH_M^0(K;\Lambda).
\]
Its image is the closure of the finite clopen-unit span, and restriction to the fiber $K_p$ takes $\iota_\pi(f)$ to $f(p)1_{K_p}$.
\end{theorem}
\begin{proof}
For a locally constant function $f=\sum_i\lambda_i1_{P_i}$, define $e(f)=\sum_i\lambda_ie_{P_i}$ and pass to reduction.
Refinement compatibility proves that this is well-defined; the component product and norm formulas make it a unital isometric algebra map.

Locally constant functions are dense for the uniform Novikov norm.
Indeed, continuity gives a finite cover of compact $P$ on each member of which $f$ varies by valuation greater than any prescribed real $A$.
A finite disjoint clopen refinement exists by the clopen basis and compactness.
Sample $f$ on each atom to obtain a locally constant $f_A$ with $\inf_P\nu(f-f_A)>A$.
The space $C(P,\Lambda)$ is complete: a uniform Cauchy sequence has a uniform limit in the complete field, and a uniform limit of continuous functions is continuous.

The reduced supported target is Banach by Section~\ref{sec:setup}, so $e$ has a unique isometric linear extension.
Products obey $\sigma(xy)\ge\sigma(x)+\sigma(y)$ and are continuous on bounded sets.
Taking limits proves multiplicativity and preservation of the unit.
Isometry makes the image closed and identifies it with the claimed closure.
The restriction is contractive, and on finite step functions it equals $f(p)1_{K_p}$.
Taking the limit gives the fiber identity.
\end{proof}

Lemma~\ref{lem:fiber-unit} verifies every fiber hypothesis of this theorem for \eqref{eq:model}.
Proposition~\ref{prop:CO} and continuity then identify the closed--open coefficient with $f(p)$ for all $f$.
This proves the embedding and detection assertions of Theorem~\ref{thm:main-sector}.

Every reduced class lifts to full cohomology by the definition of $Z/\overline B$.
For classes arising from coefficient functions we can choose a lift by summing cocycles for successive locally constant approximations in a single telescope.

\begin{proposition}[Convergent cocycle realizations]\label{prop:full-lifts}
Every $\iota_\pi(f)$ in Theorem~\ref{thm:general-sector} is realized by a convergent sum of cocycles for finite linear combinations of clopen units in one fixed completed field telescope.
After multiplication by one positive Novikov power this cocycle is integral.
More explicitly, if $C_m$ are clopen and $a_m\ge m$ tend to infinity, starting at $m\ge2$, then $\sum_mT^{a_m}1_{C_m}$ has an integral cocycle realization whose reduced class is its image under $\iota_\pi$.
\end{proposition}
\begin{proof}
Write $v_P(g)=\inf_{p\in P}\nu(g(p))$ and choose locally constant approximants $f_j$ with $v_P(f-f_j)>j$.
The full classes $e(f_{j+1}-f_j)$ have full spectral value greater than $j$ by Proposition~\ref{prop:clopen}.
In one fixed field telescope choose cocycles $z_j$ for these classes with $v(z_j)>j$, and choose $z_0$ for $e(f_1)$.
Then $z=z_0+\sum_{j\ge1}z_j$ converges and $dz=0$ by continuity.
Its reduced class is the desired limit.
One scalar makes $z_0$ and the whole series integral.

For the explicit assertion choose full cocycles $u_m$ for $e_{C_m}$ with $v(u_m)>-1$. Then
\begin{equation}\label{eq:actual-series}
 z=\sum_m T^{a_m}u_m
\end{equation}
converges in the integral lattice, since the summand valuations exceed $m-1$.
The differential vanishes termwise and hence on the sum.
Continuity of the quotient and of the restriction or closed--open maps gives the stated evaluations.
We have chosen representatives before summing; no limiting primitive or identification of a limit of boundaries with a full boundary is involved.
\end{proof}

The reduced class is canonical. Different choices of the cocycles in this proposition are not claimed to give the same full class; their difference can have infinite spectral valuation.

\begin{corollary}[Dense sets of fibers and nonambient classes]\label{cor:dense}
For $S\subset P$, the family $\{\lambda_p:p\in S\}$ detects all classes of $E_P$ if and only if $S$ is dense in $P$. If $S$ is dense, then
\[
 \sigma_{K_P}(x)=\inf_{p\in S}\nu(\lambda_p(x))\qquad(x\in E_P).
\]
When $P$ is infinite no finite family of these evaluations detects $E_P$.
A class $\iota_P(f)$ is in the ambient degree-zero image exactly when $f$ is constant.
In particular every nonconstant function in Proposition~\ref{prop:full-lifts} has nonambient full lifts.
\end{corollary}
\begin{proof}
A continuous function vanishing on a dense set vanishes everywhere.
Conversely, if $\overline S\ne P$, choose a nonempty clopen set $C$ disjoint from $\overline S$.
The nonzero $e_C$ is in the kernel of every evaluation at a point of $S$.
For the valuation statement, whenever $f(p)\ne0$, continuity gives a neighborhood on which $\nu(f)$ equals $\nu(f(p))$: require $\nu(f(q)-f(p))>\nu(f(p))$.
A dense set meets this neighborhood.
This proves equality of the infima, including the zero function.
A finite subset of an infinite compact Hausdorff space is closed and is not dense.

As $M$ is aspherical and the grading is integral with degree-zero coefficients, $\QH^0(M;\Lambda)=\Lambda1$.
Its unital ambient restriction maps precisely to the constant functions.
The coefficient embedding is injective, so the last assertions follow, first in reduced and then in full cohomology.
\end{proof}

Theorem~\ref{thm:general-sector} identifies the closure of the clopen-unit span.
Proving that this is all of $\rSH_M^0(K_P;\Lambda)$ requires control of arbitrary completed cycles.
The finite-stage comparison \cite[Theorems~4.8 and~5.7]{PartI} and finite-cutoff continuity \cite[Theorem~2.8]{PartII} alone do not supply that control.
Part~IV answers this question for the two-torus \cite[Theorem~1.1]{PartIV}.

\section{Marked Hamiltonian dependence}\label{sec:weighted}

The coefficient sector is fixed in the unweighted theory.
Hamiltonian dependence requires a specified continuation marking, not a choice of algebraic identifications of the resulting groups.
For a bounded lower semicontinuous profile $h$, choose a constant $b\ge0$ with $h+b\ge0$.
Ordered continuation from $F_{P,0}$ to $F_{P,h}+b$, followed by the inverse of the scalar marking for $b$, defines $I_h$.
The coherent comparisons and the scalar cancellation in \cite[Theorem 3.3 and Proposition 3.6 with its proof]{PartI} give independence of $b$, transitivity and restriction compatibility for arbitrary corresponding full or reduced classes.
For a smooth global time scalar $k(t)$, the marking in \cite[Section 3.4, immediately before Proposition 3.6]{PartI} is
\begin{equation}\label{eq:scalar-marking}
 S_k=T^{\int_0^1k(t)\,dt}\,\id_{\rm raw},\qquad
 \sigma_{F+k}(S_kx)=\sigma_F(x)+\int_0^1k(t)\,dt.
\end{equation}
The raw energy-basis identification alone would give a different marking.
These field maps and their bounded inverses descend to reduced cohomology.
We do not assert that $I_h$ preserves the unweighted product or its unit.

Bounded comparison for arbitrary corresponding classes \cite[Proposition 3.6]{PartI} and \eqref{eq:scalar-marking} imply the estimate
\begin{equation}\label{eq:profile-continuity}
 \left|\sigma_{F_{P,h}}(I_hx)-\sigma_{F_{P,k}}(I_kx)\right|
 \le \int_0^1\sup_{p\in P}|h(t,p)-k(t,p)|\,dt
\end{equation}
for nonzero reduced $x$ and continuous real-valued $h,k$.
For continuous profiles, bound their pointwise difference by smooth time scalars with arbitrarily small excess integral and apply ordered comparison in both directions.
The same argument gives the corresponding ordered inequalities before reduction.
This is a real estimate on filtration losses; it does not make small real scalar shifts close in the Novikov topology.

\begin{lemma}[Weighted finite disjoint descent]\label{lem:weighted-descent}
Let $P_1,\ldots,P_N$ be pairwise disjoint compact subsets of the base torus, and let $h_i(t)$ be smooth time scalars.
Put $F_i=h_i(t)$ on $K_{P_i}$ and $+\infty$ elsewhere, and $F=\min_iF_i$.
The restriction induces an integral cohomology isomorphism
\[
 H^*(\SC_<(F;R))\longrightarrow\bigoplus_i H^*(\SC_<(F_i;R)).
\]
Consequently it satisfies the exact minimum formula of Lemma~\ref{lem:integral-norm} on full and reduced field cohomology.
\end{lemma}
\begin{proof}
Empty pieces contribute contractible complexes.
The assertion is immediate with at most one nonempty piece, so assume that at least two remain.
Choose disjoint smooth open base neighborhoods $U_{i,0}$ with separated compact closures, of mutual distance at least $d_0>0$.
Choose nested cutoffs $\chi_{i,j}\in[0,1]$ equal to one near $P_i$, with positivity set $U_{i,j}\Subset U_{i,0}$, possibly disconnected with smooth boundary, flat on that boundary, with $\supp\chi_{i,j+1}\subset\{\chi_{i,j}=1\}$ and $U_{i,j}$ shrinking to $P_i$.
Nested smooth neighborhoods and smooth bump functions give these cutoffs for any compact $P_i$.

Take $a_j$ strictly increasing to $+\infty$, with $a_j>\max_{i,t}h_i(t)+1$, and $\epsilon_j$ strictly decreasing to zero. Set
\[
 A_{i,j}(t,p)=a_j-(a_j-h_i(t)+\epsilon_j)\chi_{i,j}(p),\qquad
 A_{S,j}=\min_{i\in S}A_{i,j},\qquad A_{\varnothing,j}=a_j.
\]
The disjoint flat wells make every $A_{S,j}$ smooth.
Each equals $h_i-\epsilon_j$ near $P_i$ for $i\in S$, and tends to the required extended function.
All rays strictly increase.
Indeed, expanding $A_{i,j+1}-A_{i,j}$ gives the nonnegative term $(\chi_{i,j}-\chi_{i,j+1})(a_j-h_i+\epsilon_j)$ and
\[
 (1-\chi_{i,j+1})(a_{j+1}-a_j)
 +\chi_{i,j+1}(\epsilon_j-\epsilon_{j+1})
 \ge\min\{a_{j+1}-a_j,\epsilon_j-\epsilon_{j+1}\}>0.
\]
The same lower gap holds for the finite minima.

At each stage add the same generic perturbation $B_j(t,p,q)$ to all finitely many corners $A_{S,j}$.
Choose its $C^0$ norm smaller than $\epsilon_j/2$ and one quarter of both adjacent stage gaps, and its $C^2$ norm arbitrarily small.
All corners can be made nondegenerate simultaneously: each condition is open dense and there are finitely many.
Require also that the $p$-component of $X_{B_j}$ has norm less than $d_0/3$.
The $p$-component of $X_{A_{S,j}}$ is zero, since $A_{S,j}$ depends only on $t,p$.
Thus no orbit of any corner in a time interval of length one can visit two different $U_{i,0}$.

For disjoint nonempty $S,T$ we have smooth identities
\begin{align*}
 \min(A_{S,j}+B_j,A_{T,j}+B_j)&=A_{S\cup T,j}+B_j,\\
 \max(A_{S,j}+B_j,A_{T,j}+B_j)&=a_j+B_j.
\end{align*}
The strict inequality loci are the two disjoint unions of the $U_{i,j}$, times the time circle and $q$-torus.
Their closures are separated; their complements are closures of open sets; and no periodic orbit of any of the four corners meets both loci.
These are exactly the min/max hypotheses of \cite[Proposition 4.1.1]{VarolgunesMV}.
Its integral square is acyclic at every stage.

Use coherent monotone continuation between the squares.
The total cone of their algebraic telescopes is acyclic, since its cohomology is the direct limit of the zero cohomologies of the stage cones; cones commute with telescopes by \cite[Lemma 2.1.9]{VarolgunesMV}.
It is degreewise free over $R$ before completion.
Proposition 5.30 of \cite{AGV} gives an integral contraction at this algebraic stage.
An $R$-linear map preserves every $T^a$ submodule and extends continuously to completion.
Finite total cones commute with completion, so the completed square is homotopy cartesian over $R$.
Its max corner accelerates to $+\infty$ and is the contractible empty-support object.
The remaining arrows are restrictions.
This proves the isomorphism for two groups of wells, and induction proves the finite assertion.
Lemma~\ref{lem:integral-norm} supplies the exact norm without asserting a filtered chain inverse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-weighted}]
For $f=0$ the two sides are $+\infty$, so suppose $f\ne0$.
First let both $f$ and $h$ be constant in $p$ on a common finite clopen partition $P=\coprod_iP_i$, with $f=\lambda_i$ and smooth time profile $h_i$ on $P_i$.
Naturality of restriction under continuation identifies the $i$th component of $I_h\iota_P(f)$ with $S_{h_i}(\lambda_i1_{K_{P_i}})$.
By Lemma~\ref{lem:weighted-descent}, \eqref{eq:scalar-marking} and the unit normalization,
\begin{equation}\label{eq:weighted-step}
 \sigma_{F_{P,h}}(I_h\iota_P(f))
 =\min_i\left(\nu(\lambda_i)+\int_0^1h_i(t)\,dt\right).
\end{equation}

Keep $f$ locally constant and now allow any continuous real-valued $h$.
Compact uniform continuity gives finite clopen partitions on which $h(t,p)$ varies uniformly little for all $t$.
Sample $h(t,p_i)$ in each cell and approximate these finitely many continuous periodic functions uniformly by smooth periodic functions.
Refining also by the partition of $f$ gives profiles $h^{(m)}$ of the preceding type with $\|h^{(m)}-h\|_\infty\to0$.
Formula~\eqref{eq:profile-continuity} compares the left sides of \eqref{eq:weighted-step}, and the same real error bounds the difference of the right-side infima.
This proves the formula for locally constant $f$ and continuous $h$.

Finally choose locally constant $f_m\to f$ uniformly in the Novikov topology.
The fixed map $I_h$ has bounded filtration loss, so $I_h\iota_P(f_m)\to I_h\iota_P(f)$ in reduced cohomology.
Write $\eta(p)=\int h(t,p)\,dt$ and
\[
 w_h(f)=\inf_{p\in P}(\nu(f(p))+\eta(p)).
\]
Since $\eta$ is bounded, $w_h(f-f_m)\to+\infty$.
For $f\ne0$, $w_h(f)$ is finite, and the ultrametric inequality then gives $w_h(f_m)=w_h(f)$ for large $m$.
The analogous fact holds for convergent nonzero reduced classes and their spectral valuations.
Passing to the limit proves the formula.

If $H_t|_{L_p}$ is constant, then $dH_t$ vanishes on $TL_p$.
Since $L_p$ is Lagrangian, $X_{H_t}$ is tangent to $L_p$, and the flow preserves it.
The supported extended function depends only on the stated restriction, so arbitrary smooth behavior off $K_P$ makes no change to the computed value.
\end{proof}

For continuous profiles, we obtain the upper bound also by evaluating on a single fiber.
For a continuous time scalar we use the bounded continuation identification, whose valuation shift follows from \eqref{eq:profile-continuity} by smooth approximation.
Restrict the weighted closed class to $L_p$, undo the global scalar marking for $h(t,p)$, and apply the unweighted closed--open map for support $L_p$.
Naturality of restriction under continuation identifies this composite on $I_hx$ with $\lambda_p(x)$.
Restriction is contractive and the scalar shift is exact; hence, for any reduced degree-zero $x$,
\begin{equation}\label{eq:weighted-probe}
 \sigma_{F_{P,h}}(I_hx)\le\nu(\lambda_p(x))+\eta(p).
\end{equation}
This order of operations avoids imposing the stronger order condition of \cite[Section~5]{TV} on time-dependent weighted data.
On the coefficient subspace, finite disjoint descent gives the matching lower bound.

There are two topologies in this proof.
Uniform real approximation of $h$ controls a real filtration error.
Uniform approximation in the Novikov norm of $f$ controls convergence of classes.
In particular the expression $p\mapsto T^{\eta(p)}f(p)$ need not be in $C(P,\Lambda)$: for unequal real numbers $a,b$, $\nu(T^a-T^b)=\min(a,b)$, even if $|a-b|$ is very small.
Formula~\eqref{eq:main-weighted} is a statement about transported classes, not this generally discontinuous multiplication operator.

For a smooth $H$ whose restriction is only close to $h$, let $F_{K_P,H}$ equal $H$ on $S^1\times K_P$ and $+\infty$ elsewhere, and let $I_H$ be the same bounded continuation marking.
It gives the further estimate
\[
 \left|\sigma_{F_{K_P,H}}(I_H\iota_P(f))-w_h(f)\right|
 \le\int_0^1\sup_{p\in P,\,q\in\T^n}|H_t(p,q)-h(t,p)|\,dt
\]
for $f\ne0$. No exact formula for an arbitrary restriction, or filtration-preserving inverse for an arbitrary $H$, is asserted.

\section{Singular supports and explicit completed classes}\label{sec:examples}

\subsection{A convergent sequence of fibers}
Take $n=1$ and
\[
 P=\{0\}\cup\{p_m=2^{-m}:m\ge2\}.
\]
Each singleton $\{p_m\}$ is clopen in $P$. Choose full cocycles $u_m$ for $e_{\{p_m\}}$ in one fixed telescope with $v(u_m)>-1$, using their spectral valuation zero. Then
\begin{equation}\label{eq:sequence-cycle}
 z=\sum_{m\ge2}T^m u_m
\end{equation}
is an integral cocycle: its summands have valuations greater than $m-1$.
Its reduced class is $\iota_P(f)$, where $f(0)=0$ and $f(p_m)=T^m$.
The function is continuous at the accumulation point since $m\to\infty$, and has infinite range.
Thus this is neither a finite clopen step class nor an ambient degree-zero class.
In particular the integral cocycle cannot represent an ambient full field class.

Its spectral value is $\sigma_{K_P}([z]_{\red})=2$.
Extend the coordinate $p$ smoothly to the base circle, agreeing with it near $[0,1/4]$.
The autonomous profiles $h_+(p)=p$ and $h_-(p)=-p$ then come from smooth Hamiltonians.
Theorem~\ref{thm:main-weighted} gives
\[
 \sigma_{F_{P,h_+}}(I_{h_+}[z]_{\red})
 =\min_{m\ge2}(m+2^{-m})=\frac94,
 \qquad
 \sigma_{F_{P,h_-}}(I_{h_-}[z]_{\red})
 =\min_{m\ge2}(m-2^{-m})=\frac74.
\]
In both cases the minimum occurs at $m=2$; subsequent values are larger.
The point $0$ contributes $+\infty$ because the evaluation there is zero.
These values describe a completed intrinsic class unavailable to an ambient-only spectral envelope, whose degree-zero classes have constant evaluation functions.

\subsection{A Cantor family}
Let $b=1/4$ and realize a scaled ternary Cantor set as
\[
 P_b=\left\{b\sum_{m\ge1}\frac{2d_m}{3^m}:d_m\in\{0,1\}\right\}.
\]
The digits $d_m:P_b\to\{0,1\}$ are well-defined locally constant functions; the usual ternary endpoint ambiguity does not give two expansions using only $0$ and $2$. Set
\begin{equation}\label{eq:cantor-f}
 f(p)=\sum_{m\ge1}T^{m+1}d_m(p).
\end{equation}
This converges uniformly in the Novikov topology.
The first differing digit of two points supplies a nonzero leading coefficient of their difference, so $f$ is injective and is not a finite step function.
Choose full cocycles $u_m$ for the clopen digit units $e_{\{d_m=1\}}$, again with $v(u_m)>-1$.
Then $z=\sum_{m\ge1}T^{m+1}u_m$ is an integral cocycle with reduced class $\iota_{P_b}(f)$, which is nonambient.

At a point whose first nonzero digit is $k$, $\nu(f)=k+1$; at $0$, $f=0$.
Hence $\sigma([z]_{\red})=2$.
For $h_+=p$, the lowest value in the $k=1$ cylinder occurs at $p=2b/3$, while every $k\ge2$ cylinder has valuation at least $3$.
For $h_-=-p$, the lowest value in the $k=1$ cylinder occurs at $p=b$; the other cylinders again give larger values.
Therefore
\begin{equation}\label{eq:cantor-values}
 \sigma_{F_{P_b,p}}(I_p[z]_{\red})=2+\frac{2b}{3}=\frac{13}{6},
 \qquad
 \sigma_{F_{P_b,-p}}(I_{-p}[z]_{\red})=2-b=\frac74.
\end{equation}

\subsection{Higher-dimensional and coupled profiles}
Take $P=P_b\times P_b$ in a two-dimensional base and let $f$ be \eqref{eq:cantor-f} in the first coordinate.
The preceding integral cocycle construction works directly in the four-dimensional torus by Theorem~\ref{thm:main-sector}.
No supported K\"unneth identification is needed.
For the smooth, time-dependent coupled profile
\[
 h(t,p_1,p_2)=p_1+\left(1+\tfrac12\sin(2\pi t)\right)p_1p_2,
\]
its integral is $\eta=p_1+p_1p_2$.
The minimum of $\nu(f)+\eta$ is $2+2b/3=13/6$, at $p_1=2b/3$, $p_2=0$.
For the negative profile the minimum is $2-b-b^2=27/16$, at $p_1=p_2=b$.
Points with first nonzero digit $k\ge2$ have value at least $3-b-b^2$, so they cannot improve either minimum.
Smooth cutoffs extend these formulas from the coordinate square to the base torus.
One may add arbitrary smooth terms vanishing on $K_P$, including terms coupling the $q$ coordinates, without changing the formulas.

The same construction applies directly to finite products of Cantor sets in any dimension.
Interleaving the digit functions of all coordinates in a series with strictly increasing integer exponents also gives an injective coefficient function and an integral cocycle.
These examples use the geometric proofs in dimension $2n$, not a tensor product passage from the surface case.

\section{Inverse defect and the action-profile quotient}\label{sec:group}

\subsection{The group and its action characters}
Let $\mathcal G_P$ consist of endpoints of smooth Hamiltonian paths $\phi_t$, $\phi_0=\id$, that preserve every labeled $L_p$ for all $t$. We use the subgroup defined by these Hamiltonian paths.
By a smooth change of time we may take the generators to vanish near the endpoints, so their periodic extensions are smooth and their integrated restrictions are unchanged.
Initially identify paths only through smooth homotopies with fixed endpoints inside this subgroup.
Normalize each generator by $\int_M H_t\,\omega^n=0$.
Tangency to each Lagrangian fiber is equivalent to $H_t|_{L_p}$ being constant, since the fibers are connected.
Define
\begin{equation}\label{eq:action-profile}
 \mathcal A_P([H])(p)=\int_0^1H_t|_{L_p}\,dt.
\end{equation}
This is a continuous real function, in fact the restriction to $P$ of the smooth base function $p\mapsto\int_0^1H_t(p,q_0)\,dt$ for any fixed $q_0$.

\begin{proposition}[Action-profile descent and image]\label{prop:action-group}
The function \eqref{eq:action-profile} is invariant under the stated path homotopies and descends to endpoints in $\mathcal G_P$. It is an additive homomorphism, with image
\begin{equation}\label{eq:profile-image}
 \mathcal R_P=\{u|_P:u\in C^\infty(\T_p^n,\R)\}.
\end{equation}
\end{proposition}
\begin{proof}
For normalized generators of two paths, composition and inverse are generated by
\[
 (H\#J)_t=H_t+J_t\circ\phi_{H,t}^{-1},\qquad
 \overline H_t=-H_t\circ\phi_{H,t}.
\]
Both remain normalized. Since each map preserves every fiber, their restrictions add and negate, proving additivity on paths.

For homotopy invariance, write $H_{s,t}$ for a normalized generator of a smooth homotopy $\phi_{s,t}$ with fixed endpoints. Its variation in $s$ is Hamiltonian, with normalized generator
\[
 J_{s,t}=\int_0^t(\partial_sH_{s,\tau})\circ\phi_{s,\tau}\circ\phi_{s,t}^{-1}\,d\tau.
\]
The $s$-variation also preserves each fiber, so $J_{s,t}$ is constant there. The mixed-derivative identity is
\[
 \partial_sH_{s,t}-\partial_tJ_{s,t}+\{H_{s,t},J_{s,t}\}=0,
 \qquad \{H,J\}=\omega(X_H,X_J).
\]
The bracket vanishes on every $L_p$ because both vector fields are tangent and the fiber is Lagrangian.
Fixed endpoints give $J_{s,0}=J_{s,1}=0$ as normalized functions.
Integration over $t$ proves homotopy invariance.

Endpoint descent needs the stronger assertion that every fiber-preserving Hamiltonian loop has zero profile.
On a closed symplectically aspherical manifold with $c_1|_{\pi_2}=0$, a normalized Hamiltonian loop has contractible evaluation orbits and zero action \cite[Theorem 1.1 and Proposition 3.1]{Schwarz}; see also \cite[Lemma 2.2]{Zapolsky}.
Both hypotheses hold on our torus.
An evaluation loop starting on $L_p$ remains in it, and injectivity of $\pi_1(L_p)\to\pi_1(M)$ makes it contractible in $L_p$.
Cap it there; its symplectic area is zero.
The vanishing loop action therefore implies $\int H_t|_{L_p}\,dt=0$ (independently of the opposite action sign in \cite{Zapolsky}).
Concatenating one path with the reverse of another having the same endpoint, with a smooth time reparameterization at the joins, gives a loop of zero profile.
This proves endpoint descent and identifies the point evaluations, up to the stated sign convention, with the known Lagrangian action characters of \cite[Proposition 1.8 and Section 2.2]{Zapolsky}.

We already proved the image is contained in \eqref{eq:profile-image}.
Conversely take a smooth base function $u$.
Since $P$ lies in a proper coordinate cube, choose a smooth base function $\beta$ supported away from $P$ with normalized Haar integral $\int\beta=1$.
Put $\bar u=\int u$ and
\[
 H_u(p,q)=u(p)-\bar u\,\beta(p).
\]
This autonomous Hamiltonian has zero ambient mean, is constant on every torus fiber, and equals $u$ on $K_P$.
It realizes the desired profile.
In particular all real constant profiles are realized despite ambient normalization.
\end{proof}

For a nonempty clopen $C\subset P$, define the subadditive intrinsic selector
\[
 \rho_C(g)=-\sigma_{F_{P,h}}(I_h e_C),
\]
where $H$ is any normalized fiber-preserving path to $g$ and $h=H|_{K_P}$. By Theorem~\ref{thm:main-weighted} and Proposition~\ref{prop:action-group}, this is well-defined on endpoints and
\begin{equation}\label{eq:selector-profile}
 \rho_C(g)=-\min_{p\in C}\mathcal A_P(g)(p),\qquad
 \rho_C(g)+\rho_C(g^{-1})=\osc_C\mathcal A_P(g).
\end{equation}
Subadditivity follows from $\min(a+b)\ge\min a+\min b$.

\begin{corollary}[Unbounded inverse defect]\label{cor:inverse}
If $C$ contains at least two points, $\rho_C$ is not a quasimorphism, and its positive homogenization is not a homogeneous quasimorphism.
If $C=\{p\}$ is clopen, $\rho_C=-\mathcal A_P(\cdot)(p)$ is a single-fiber action character on this subgroup.
\end{corollary}
\begin{proof}
Choose a smooth real base function $u$ separating two points of $C$, and the normalized Hamiltonian $H_u$ from the preceding proof.
Let $g$ be its time-one map.
The autonomous Hamiltonian $mH_u$ generates $g^m$, with profile $mu|_P$.
Thus
\[
 \rho_C(g^m)+\rho_C(g^{-m})=m\osc_Cu\longrightarrow+\infty.
\]
A quasimorphism of bounded defect would bound this expression by its defect plus the absolute value at the identity, which here is zero.
Moreover $\rho_C(g^m)/m=\rho_C(g)$ for every positive integer $m$, so positive homogenization leaves the function unchanged and does not restore inverse antisymmetry.
For a singleton, \eqref{eq:selector-profile} is exactly a character.
\end{proof}

The failure is compatible with $e_C^2=e_C$.
The idempotent relation alone gives no uniform bound for inverse pairs.
The hypotheses used for spectral quasimorphisms in \cite[preprint, Theorem~3.1]{EP}, \cite[preprint, Theorem~3.1 and Corollary~3.3]{Lanzat}, and \cite[preprint, Theorem~16.3 and Lemma~16.5]{FOOO} include substantive field-factor or duality estimates; idempotency in the algebra constructed here is not their replacement.
No quasimorphism on the whole Hamiltonian group is claimed.

\begin{theorem}[The intrinsic action-profile pseudometric]\label{thm:pseudometric}
For $g,h\in\mathcal G_P$, put
\begin{equation}\label{eq:pseudometric}
 d_P(g,h)=\rho_P(g^{-1}h)+\rho_P(h^{-1}g)
 =\osc_P\bigl(\mathcal A_P(g^{-1}h)\bigr).
\end{equation}
This is a bi-invariant pseudometric. Its zero subgroup is
\[
 \mathcal N_P=\{g\in\mathcal G_P:\mathcal A_P(g)\text{ is constant on }P\}.
\]
The metric quotient is the additive normed group $\mathcal R_P/\R$, with oscillation norm, and its metric completion is $C(P,\R)/\R$. Nondegeneracy is asserted only on this quotient.
\end{theorem}
\begin{proof}
Equation~\eqref{eq:selector-profile} gives the second equality in \eqref{eq:pseudometric}, so this pseudometric arises from the computed intrinsic selectors.
The oscillation is nonnegative, symmetric under sign, and subadditive.
The homomorphism $\mathcal A_P$ has abelian image, so its value on $g^{-1}h$ is unchanged by simultaneous left or right translation and by conjugation.
These facts prove the metric properties and the displayed kernel.
Proposition~\ref{prop:action-group}, including the realization of all constants, then identifies the quotient isometrically with $\mathcal R_P/\R$.

Real locally constant functions on $P$ are uniformly dense in $C(P,\R)$ by clopen refinement.
Each extends smoothly to the base: separate its finitely many compact clopen cells by disjoint open neighborhoods and use smooth functions equal to one near each cell.
Hence $\mathcal R_P$ is dense in $C(P,\R)$.
Fix $p_0\in P$ and represent each class modulo constants by the function vanishing at $p_0$.
On this closed subspace,
\[
 \|f\|_\infty\le\osc_P f\le2\|f\|_\infty.
\]
It is complete. This proves the completion assertion, including the trivial quotient when $P$ has one point.
\end{proof}

In general $\mathcal R_P\ne C(P,\R)$.
On the convergent sequence above, the continuous function $u(0)=0$, $u(2^{-m})=2^{-m/2}$ has unbounded difference quotients at zero and cannot be the restriction of a smooth function.
The square-root function gives the same obstruction along points of the scaled Cantor set approaching zero.
Thus smooth extension is used only for locally constant approximants and for the specified image, not for every continuous real profile.

The kernel can contain nontrivial tangential motions.
On the sequence example take its isolated point $p_*=1/4$, an even cutoff $\chi$ supported in a small interval $(-r,r)$ and equal to one near zero, with $(p_*+[-r,r])\cap P=\{p_*\}$, and a positive smooth periodic function $k(q)$.
Then
\[
 H(p,q)=\epsilon(p-p_*)\chi(p-p_*)k(q)
\]
is smooth and normalized: its base integral vanishes by oddness.
Its restriction to every fiber in $P$ is zero, while on $L_{p_*}$ its vector field is $-(\epsilon/A)k(q)\partial_q$.
For $0<\epsilon\max k/A<1$, its time-one map moves points of this fiber and has zero profile.
This is a concrete nonidentity element of $\mathcal N_P$.
On a perfect Cantor set in one base dimension, a smooth function vanishing on all fibers instead has zero base derivative there; the preceding tangential example is not asserted in that case.
A path generated by a Hamiltonian supported off $K_P$ always ends in the kernel, since normalization subtracts the same time function on every fiber.
The metric is therefore not a pointwise norm of a Hamiltonian diffeomorphism.
Its real Banach completion should also not be confused with the Novikov algebra $C(P,\Lambda)$ of Theorem~\ref{thm:main-sector}.

\section{A bounded ambient comparison}\label{sec:ambient}

We return to a general compact set $K$ in a closed connected symplectic manifold $M$, with the ambient conventions of \cite[Lemma~6.1 and Theorems~6.2, 6.9]{PartI}.
Here $\operatorname{tr}(a)=\langle a,[M]\rangle$ and $\nu_A$ denotes the minimum coefficient valuation on quantum cohomology.
Write $c_K(a;h)$ for the ambient semicontinuous envelope with value $h$ on $K$ and $+\infty$ outside, and write $B_K=\sup_{\operatorname{tr}(a)=1}c_K(a;0)$.
By \cite[Lemma 5.6 and Theorem 6.9]{PartI}, its equivalent acceleration characterization is
\[
 B_K=\sup_j\bigl(-c_M(1;-G_j)\bigr),
\]
where nonnegative autonomous $G_j$ vanish near $K$ and increase to $\chi_K$.

\begin{proposition}\label{prop:ambient-bound}
If $B_K<\infty$, $a\ne0$ is an ambient class, and $H$ is a smooth Hamiltonian compactly supported in $S^1\times\Int K$, then
\begin{equation}\label{eq:ambient-bound}
 0\le c_K(a;H|_K)-c_M(a;H)\le B_K.
\end{equation}
The constant $B_K$ is optimal uniformly in $a,H$. With matching baseline normalizations, any existing local and ambient homogenizations from the same ambient class agree for such generators.
\end{proposition}
\begin{proof}
The support of every $G_j$ is disjoint from that of $H$, so $H\#G_j=H+G_j$ and $(H+G_j)\#(-G_j)=H$. The smooth superadditive spectral triangle \cite[equation (2.12)]{PartI} gives
\[
 c_M(a;H+G_j)\le c_M(a;H)-c_M(1;-G_j)
 \le c_M(a;H)+B_K.
\]
Monotonicity gives $c_M(a;H+G_j)\ge c_M(a;H)$.

These nonstrict smooth functions are numerically cofinal for the envelope.
Indeed, let $J<F_{K,H}$ be a strict smooth minorant.
On $K$ the inequality $J<H$ has a uniform positive margin, so it persists in a neighborhood of $K$.
On the compact complement of that neighborhood, $G_j\to+\infty$ increasingly and eventually dominates $J-H$ uniformly, by a finite open cover.
Therefore $J\le H+G_j$ for some $j$.
Conversely $H+G_j\le F_{K,H}$; an arbitrarily small negative scalar shift is a strict minorant.
Taking suprema and then removing this scalar error proves \eqref{eq:ambient-bound}.

For sharpness use $H=0$.
In the normalization of \cite[equation (2.7) and Lemma 6.1]{PartI}, $\operatorname{tr}(a)=1$ implies $c_M(a;0)=\nu_A(a)\le0$.
Thus the difference at $H=0$ is at least $c_K(a;0)$; its supremum over trace-one classes is $B_K$.
Attainment is unnecessary.
For iterates, the compact interior support remains inside the same compact subset of $\Int K$.
Apply \eqref{eq:ambient-bound} to the iterated generator and divide by its iteration number.
Fixed baseline subtractions also disappear after division.
Whenever the compared limits exist, they are equal.
No existence of a homogenization, or extension to arbitrary setwise-preserving Hamiltonians, follows from this argument.
\end{proof}

\end{document}